\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,left=2.7cm,right=2.7cm,top=2.7cm,bottom=2.6cm,headheight=14pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=teal,
  citecolor=teal,
  urlcolor=teal,
  bookmarks=true,
  bookmarksnumbered=true,
  bookmarksopen=false,
  hypertexnames=false,
  pdfstartview=Fit,
  unicode=true,
  pdftitle={Sums of two powerful numbers and canonical heights of rational maps},
  pdfsubject={Two consequences of the truncated Vojta inequality},
  pdfkeywords={Erdos problem 943, dynamical Lang conjecture, uniform boundedness, Vojta},
  pdfauthor={}
]{hyperref}

\definecolor{navy}{RGB}{22,43,65}
\definecolor{teal}{RGB}{0,90,98}

\makeatletter
\def\ps@myheadings{%
  \let\@oddfoot\@empty
  \let\@evenfoot\@empty
  \def\@oddhead{\small\color{navy}\textsc{Sums of powerful numbers and canonical heights}\hfill\thepage}%
  \let\@evenhead\@oddhead
  \let\@mkboth\@gobbletwo
}
\renewcommand\section{\@startsection {section}{1}{\z@}%
  {-2.6ex \@plus -0.5ex \@minus -0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\Large\bfseries\color{navy}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.0ex \@plus -0.4ex \@minus -0.2ex}%
  {0.75ex \@plus 0.15ex}%
  {\normalfont\large\bfseries\color{navy}}}

\renewenvironment{thebibliography}[1]
     {\section*{\refname}%
      \@mkboth{\MakeUppercase\refname}{\MakeUppercase\refname}%
      \vspace{0pt}%
      \list{\@biblabel{\@arabic\c@enumiv}}%
           {\settowidth\labelwidth{\@biblabel{#1}}%
            \leftmargin\labelwidth
            \advance\leftmargin\labelsep
            \@openbib@code
            \usecounter{enumiv}%
            \let\p@enumiv\@empty
            \renewcommand\theenumiv{\@arabic\c@enumiv}%
            \setlength{\topsep}{0pt}%
            \setlength{\partopsep}{0pt}%
            \setlength{\parsep}{0pt}%
            \setlength{\itemsep}{11.5pt}}%
      \sloppy
      \clubpenalty4000
      \@clubpenalty \clubpenalty
      \widowpenalty4000%
      \sfcode`\.\@m}
     {\def\@noitemerr
       {\@latex@warning{Empty `thebibliography' environment}}%
      \endlist}
\makeatother

\numberwithin{equation}{section}

\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Bad}{Bad}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PrePer}{PrePer}
\DeclareMathOperator{\Rat}{Rat}

\begin{document}
\thispagestyle{plain}

{\centering
{\huge\bfseries\color{navy} Sums of two powerful numbers\\[3pt] and canonical heights of rational maps\par}
\vspace{8.6pt}
{\small 13 December 2026\par}
}

\phantomsection\addcontentsline{toc}{section}{Abstract}
\begin{abstract}
\noindent Assuming the truncated Vojta inequality on products of the projective line marked at $0,1,\infty$, we prove two bounds. First, for every $\varepsilon > 0$, each positive integer $n$ has $O_\varepsilon(n^\varepsilon)$ representations as a sum of two powerful numbers, as asked in Erd\H{o}s Problem~943. Second, for every rational map $f$ of degree $d \ge 2$ over a number field $K$ of degree at most $D$, the canonical height of each wandering $K$-point is at least $c_{d,D}(1 + h_{\min})$, where $c_{d,D} > 0$ and $h_{\min}$ is the least coefficient height among $K$-conjugates of $f$. This implies Silverman's dynamical Lang conjecture, including the minimal resultant term, and the Morton--Silverman uniform boundedness conjecture on $\mathbb{P}^1$.
\end{abstract}

\section{Main results}

Both results use the truncated height inequality \eqref{eq:V} stated in Section~\ref{sec:counting}. A prime contributes only once to the count, however many coordinates meet the boundary there.

A positive integer is \emph{powerful} if every prime dividing it occurs with exponent at least two. This includes $1$. Write $R(n)$ for the number of ordered pairs of positive powerful integers $(a,b)$ with $a+b = n$. We allow $a = b$ and arbitrary common divisors. Erd\H{o}s~\cite[p.~34]{erdos} asked whether $R(n) = o(n^\varepsilon)$ for every $\varepsilon > 0$.

\begin{thmA}[Erd\H{o}s Problem 943 {\cite{bloom}}]
Assume~\eqref{eq:V} for rational points. For every $\varepsilon > 0$ there is a constant $C_\varepsilon$ such that $R(n) \le C_\varepsilon n^\varepsilon$ for all $n \ge 1$.
\end{thmA}

For a rational map $f$ of degree $d \ge 2$ over a number field $K$, let $h(f)$ be the absolute logarithmic projective height of the coefficients of two coprime binary forms of degree $d$ representing $f$. Write
\[
\mathcal{H}_K(f) = 1 + \min_{\gamma \in \PGL_2(K)} h(\gamma f \gamma^{-1}), \qquad
\widehat{h}_f(P) = \lim_{j \to \infty} d^{-j} h(f^j(P)).
\]
Here $h$ denotes the absolute logarithmic Weil height. A point with infinite forward orbit is \emph{wandering}. All other points are \emph{preperiodic}.

\begin{thmB}
Assume~\eqref{eq:V}. Fix integers $d \ge 2$ and $D \ge 1$. There is a constant $c_{d,D} > 0$ such that for every $K$ with $[K:\mathbb{Q}] \le D$, every degree-$d$ map $f$ over $K$ and every wandering $P \in \mathbb{P}^1(K)$,
\[
\widehat{h}_f(P) \ge c_{d,D}\,\mathcal{H}_K(f).
\]
\end{thmB}

\begin{corollary}
Under the hypotheses of Theorem~B, $\#\PrePer(f,K)$, the number of preperiodic points in $\mathbb{P}^1(K)$, is bounded in terms of $d$ and $D$ alone.
\end{corollary}

For Theorem~A we apply~\eqref{eq:V} to several representations of the same $n$, so that all primes dividing $n$ contribute at most $\log n$ in total. For Theorem~B we find three points that a long orbit segment avoids modulo all primes outside a set of controlled weight. Sending these points to $0,1,\infty$ lets us apply~\eqref{eq:V} to the transformed orbit.

\newpage
\section{Truncated counting on a product of lines}\label{sec:counting}

For a finite set $S$ of finite primes of a number field $L$, put
\[
\wt_L(S) = \frac{1}{[L:\mathbb{Q}]} \sum_{\mathfrak{q} \in S} \log \mathrm{N}\mathfrak{q}, \qquad
\rho(L) = \frac{\log|\Disc L|}{[L:\mathbb{Q}]}.
\]
Here $\mathrm{N}\mathfrak{q}$ is the absolute norm. For finite $U \subset L \setminus \{0,1\}$, let $W_L(U)$ be the set of primes where at least one $u \in U$ reduces in $\mathbb{P}^1$ to $0,1$ or $\infty$. Outside this set, $u$ and $1-u$ are units for every $u \in U$.

\subsection{The height inequality}

We use the following case of Vojta's truncated conjecture~\cite[Conj.~2.3]{vojta}, stated as Theorem~A in the preprint of OpenAI~\cite{oai}. Fix integers $k, r \ge 1$ and a rational $0 < \eta < 1$. There are a proper closed subset $Z \subset X = (\mathbb{P}^1_{\mathbb{Q}})^k$ and a constant $C > 0$, depending only on $k, r, \eta$, such that for every tuple $t = (t_1,\dots,t_k) \in (\overline{\mathbb{Q}} \setminus \{0,1\})^k$ outside $Z$ with $F = \mathbb{Q}(t_1,\dots,t_k)$ and $[F:\mathbb{Q}] \le r$,
\begin{equation}\label{eq:V}\tag{V}
(1-\eta) \sum_{j=1}^k h(t_j) \le \rho(F) + \wt_F\,\bigl(W_F(\{t_1,\dots,t_k\})\bigr) + C.
\end{equation}

Indeed, take the base field $\mathbb{Q}$, exclude only the infinite place and use the product model over $\mathbb{Z}$. Let $\Delta$ be the reduced union of the divisors $t_j = 0,1,\infty$ for all $j$. It has simple normal crossings and is contained in $Z$. Since each factor contributes canonical degree $-2$ and boundary degree $3$,
\[
\mathcal{O}_X(K_X + \Delta) \simeq \mathcal{O}_X(1,\dots,1).
\]
Use the same ample bundle for the error term. Its Segre height is $\sum_j h(t_j)$. Truncation counts each prime once even at a crossing~\cite[\S1.1]{oai}. Absorbing bounded height errors gives~\eqref{eq:V}.

For rational $t_j = x_j/m_j \in (0,1)$ in lowest terms with $m_j > 0$, set $y_j = m_j - x_j$. Then $h(t_j) = \log m_j$, $\rho(\mathbb{Q}) = 0$ and the primes of contact are precisely those dividing at least one $x_j y_j m_j$. Thus outside $Z$ we have
\begin{equation}\label{eq:2.1}
(1-\eta) \sum_{j=1}^k \log m_j \le \log \rad\!\left(\prod_{j=1}^k x_j y_j m_j\right) + C,
\end{equation}
where $\rad(q)$ denotes the product of the distinct primes dividing $q$.

\subsection{The exceptional set}

\begin{lemma}\label{lem:2.1}
For a fixed proper closed $Z \subset (\mathbb{P}^1)^k$ there is a constant $b_Z$ such that $U^k \subset Z$ implies $|U| \le b_Z$ for every finite $U \subset \overline{\mathbb{Q}}$.
\end{lemma}

\begin{proof}
Choose a nonzero polynomial vanishing on $Z$ in the affine chart and let $b_Z$ be its maximum degree in any one variable. If $U^k \subset Z$ and $|U| > b_Z$, fix $k-1$ inputs in $U$. Vanishing on $U$ in the remaining variable forces all coefficients to vanish on $U^{k-1}$. Repeating this argument gives the zero polynomial, a contradiction.
\end{proof}

\newpage
\section{Sums of two powerful numbers}

Chojecki~\cite[Thm.~1.2]{chojecki} gives the bound $R(n) \ll_\varepsilon n^{2/5+\varepsilon}$. We show that~\eqref{eq:2.1} restricts the squarefree parts of all but a bounded number of representations of each $n$.

\begin{proof}[Proof of Theorem~A]
Fix an integer $\ell \ge 1$ and $n \ge 2$. For each representation write
\[
g = \gcd(a,b), \quad x = a/g = u r^2, \quad y = b/g = v s^2, \quad m = n/g = x+y,
\]
with $u, v$ squarefree and $r, s > 0$. The numbers $x, y, m$ are pairwise coprime. Set
\[
u_0 = u/\gcd(u,n), \qquad v_0 = v/\gcd(v,n), \qquad W = u_0 v_0.
\]
Write $\rad_{\perp n}(q)$ for the product of the distinct primes dividing $q$ but not $n$. If $p \nmid n$ divides $xy$, then $p \nmid g$, so its exponent in $xy$ is at least two. If the exponent is odd, it is at least three, and precisely these odd exponents contribute to $W$. Thus
\begin{equation}\label{eq:3.1}
\rad_{\perp n}(xy)^2\,W \le xy \le m^2/4.
\end{equation}

\smallskip\noindent\emph{Large squarefree parts.}
Let $U_n$ consist of the fractions $t = a/n = x/m$ with $W > n^{1/\ell}$. These distinguish the ordered representations. Apply~\eqref{eq:2.1} with $k = 8\ell$ and $\eta = 1/(4\ell)$. For any tuple from $U_n^k$, primes dividing $n$ contribute at most $\log n$ in total. Each $m_j$ divides $n$, so by~\eqref{eq:3.1}
\[
\log \rad\!\left(\prod_j x_j y_j m_j\right)
\le \log n + \sum_j \log \rad_{\perp n}(x_j y_j)
\le \log n + \sum_j \log m_j - \tfrac{1}{2} \sum_j \log W_j.
\]
A tuple outside $Z$ would therefore satisfy
\[
4\log n < \tfrac{1}{2} \sum_j \log W_j \le \log n + \eta \sum_j \log m_j + C \le 3\log n + C.
\]
For $\log n > C$ this forces $U_n^k \subset Z$. Lemma~\ref{lem:2.1} bounds $|U_n|$ by a constant $B_\ell$, enlarged to cover the finitely many remaining $n$.

\smallskip\noindent\emph{Small squarefree parts.}
Fix $g, u, v$. Each solution of $u r^2 + v s^2 = m$ under consideration gives a unit $z = r s^{-1} \bmod m$ with $z^2 \equiv -v u^{-1} \pmod{m}$, since $x, y$ are coprime to $m$. Equal residues imply $m \mid r_1 s_2 - r_2 s_1$. Both products are positive and strictly less than $m/\sqrt{uv} \le m$. Hence the ratios coincide, and the equation fixes the scale.

A unit has at most two square roots modulo an odd prime power and at most four modulo $2^e$. Indeed, dividing by one root reduces to $(w-1)(w+1) \equiv 0$. The factors have $\gcd$ dividing $2$, so one absorbs the full odd prime power or at least $2^{e-1}$, respectively. By the Chinese remainder theorem there are at most $2^{\omega(m)+1} \le 2\tau(n)$ solutions, where $\omega$ counts distinct prime factors and $\tau$ counts divisors.

The choices for $g, \gcd(u,n), \gcd(v,n)$ number at most $\tau(n)^3$. For $X = n^{1/\ell}$ there are at most $\sum_{j \le X} \lfloor X/j \rfloor \le X(1 + \log X)$ pairs $(u_0, v_0)$ with $W \le X$. These data determine $g, u, v$, giving
\[
R(n) \le B_\ell + 2\tau(n)^4 n^{1/\ell}(1 + \log n).
\]
For each $\alpha > 0$, $\tau(n) \ll_\alpha n^\alpha$. Indeed, $e+1 \le 2^e \le p^{\alpha e}$ for $p \ge 2^{1/\alpha}$, and for each smaller prime $(e+1)p^{-\alpha e}$ is bounded. Taking $1/\ell < \varepsilon/2$ and $\alpha = \varepsilon/16$ gives $R(n) = o(n^\varepsilon)$, as required. Also $R(1) = 0$.
\end{proof}

\newpage
\section{A uniform bound for simultaneous unit equations}

In the proof of Theorem~B we will construct many solutions of $u + (1-u) = 1$ whose two terms are units outside the same set of primes. The next lemma allows that set to vary with the heights of the solutions.

\begin{lemma}\label{lem:4.1}
Assume~\eqref{eq:V}. Fix an integer $r \ge 1$ and real numbers $a, b, A > 0$. Let $L$ be a number field of degree at most $r$, let $H \ge 1$, and let $U \subset L \setminus \{0,1\}$ be finite. If
\begin{equation}\label{eq:4.1}
aH \le h(u) \le bH \quad (u \in U), \qquad \wt_L(W_L(U)) \le AH,
\end{equation}
then $|U|$ is bounded in terms of $r, a, b, A$ alone.
\end{lemma}

\begin{proof}
For a tuple $(t_1,\dots,t_k) \in U^k$ put $F = \mathbb{Q}(t_1,\dots,t_k)$ and $e = [F:\mathbb{Q}] \le r$. We first bound both terms on the right of~\eqref{eq:V} independently of $k$.

\smallskip\noindent\emph{Counting primes over $F$.}
Each prime of $F$ counted for the tuple has every prolongation to $L$ in $W_L(U)$. The sum of the logarithmic norms of its prolongations is at least its logarithmic norm. Thus, even allowing ramification,
\[
\wt_F(W_F(\{t_1,\dots,t_k\})) \le [L:F]\wt_L(W_L(U)) \le rAH.
\]

\noindent\emph{The discriminant.}
Let $c_j > 0$ be the leading coefficient of the primitive integral minimal polynomial of $t_j$. Then $\beta_j = c_j t_j$ is integral. By the height formula~\cite[Ch.~1]{bg}, $\log c_j \le e h(t_j)$, so $h(\beta_j) \le (r+1)bH$.

The monomials in the $\beta_j$ of total degree at most $e-1$ span $F$ over $\mathbb{Q}$. Indeed, let $V_m$ be the span in degrees at most $m$. If $V_m = V_{m+1}$, the space $V_m$ contains $1$ and is stable under every generator, hence contains $\mathbb{Q}[\beta_1,\dots,\beta_k] = F$. Otherwise the dimension increases by at least one, starting at $\dim V_0 = 1$.

Choose a basis $w_1,\dots,w_e$ from these monomials. Each $w_i$ is integral and has height at most $(e-1)(r+1)bH$. For the $e$ embeddings $\sigma : F \hookrightarrow \mathbb{C}$, the square of the determinant of $(\sigma(w_i))_{\sigma, i}$ is the discriminant of this basis, equal to $\Disc F$ times the squared index of $\sum_i \mathbb{Z} w_i$ in the ring of integers of $F$. Expanding the determinant gives
\[
|\Disc F|^{1/2} \le e! \prod_{i=1}^e \max_\sigma \max\{1, |\sigma(w_i)|\} \le e! \exp\!\left(e \sum_{i=1}^e h(w_i)\right).
\]
Consequently $\rho(F) \le C_0(r,b)H$ with no dependence on the tuple length.

\smallskip\noindent\emph{Choosing $k$.}
Fix $k$ so large that $ka/2 > C_0(r,b) + rA + 1$. Apply~\eqref{eq:V} with $\eta = 1/2$. For any tuple outside its exceptional set $Z$ we would have
\[
kaH/2 \le (C_0(r,b) + rA)H + C.
\]
If $H > C$, this is impossible, so $U^k \subset Z$ and Lemma~\ref{lem:2.1} applies. For $H \le C$, Northcott's theorem~\cite[Ch.~1]{bg} bounds the total number of algebraic numbers of degree at most $r$ and height at most $bC$.
\end{proof}

\newpage
\section{Orbit segments of small canonical height}

Fix $d, D$ as in Theorem~B. Let $K$ be a number field of degree at most $D$ and let $f$ have degree $d$ over $K$. Write $x_j = f^j(x_0)$ for $x_0 \in \mathbb{P}^1(K)$.

\begin{proposition}\label{prop:5.1}
Assume~\eqref{eq:V}. There exists an integer $N = N(d,D) \ge 1$ such that
\[
x_0,\dots,x_n\ \text{distinct}, \qquad \widehat{h}_f(x_j) \le \mathcal{H}_K(f) \quad (0 \le j \le n) \quad\Longrightarrow\quad n < N.
\]
\end{proposition}

\subsection{Heights and reduction}

We record the estimates needed in the proof. All implicit constants in this section depend only on $d, D$. Heights use sup norms on homogeneous coordinates. We use the product formula with the usual local weights~\cite[Ch.~1]{bg}.

For distinct $x, y \in \mathbb{P}^1(L)$ over a number field $L$, let $C_L(x,y)$ be the set of primes where their reductions agree. Then
\begin{equation}\label{eq:5.1}
\wt_L(C_L(x,y)) \le h(x) + h(y) + \log 2.
\end{equation}
For vectors $X, Y$ representing the two points, their determinant $X \wedge Y$ is nonzero. After separate primitive normalization at a finite prime, the determinant has nonnegative order, at least one at a collision. Summing these orders with norm weights and applying the product formula to the original determinant gives~\eqref{eq:5.1}, since $|X \wedge Y| \le 2\|X\|\,\|Y\|$ at infinity.

Write $f = [F_0 : F_1]$ and $R = \Res(F_0, F_1) \ne 0$. At a finite prime $\mathfrak{p}$ of $K$, let $m_{\mathfrak{p}}$ be the minimum coefficient valuation. The normalized exponent $b_{\mathfrak{p}} = v_{\mathfrak{p}}(R) - 2d m_{\mathfrak{p}}$ is nonnegative. It vanishes precisely at primes of good reduction in these coordinates, where evaluation commutes with reduction over every extension. Put $\Bad(f) = \{\mathfrak{p} : b_{\mathfrak{p}} > 0\}$. As $R$ is a fixed integral polynomial of degree $2d$ in the coefficients, the same product formula gives
\begin{equation}\label{eq:5.2}
\wt_K(\Bad(f)) \le \frac{1}{[K:\mathbb{Q}]} \sum_{\mathfrak{p}} b_{\mathfrak{p}} \log \mathrm{N}\mathfrak{p} \le 2d\,h(f) + O_d(1).
\end{equation}
For a finite extension $L/K$, the weight of all primes above a set of primes of $K$ is at most the original weight, since $\sum_{\mathfrak{q} \mid \mathfrak{p}} [\kappa(\mathfrak{q}) : \kappa(\mathfrak{p})] \le [L:K]$.

Finally, uniformly for $x \in \mathbb{P}^1(\overline{\mathbb{Q}})$,
\begin{equation}\label{eq:5.3}
|h(f(x)) - d h(x)| \le C_d(1 + h(f)), \qquad |\widehat{h}_f(x) - h(x)| \le \frac{C_d}{d-1}(1 + h(f)).
\end{equation}
Evaluation gives the upper bound for $h(f(x))$. For the lower bound the adjugate of the Sylvester matrix gives identities
\[
R X_j^{2d-1} = A_j F_0 + B_j F_1 \qquad (j = 0,1).
\]
Here $A_j, B_j$ are binary forms of degree $d-1$ with coefficients of degree $2d-1$ in the map coefficients. Taking local maxima, summing and using the product formula for $R$ yields $(2d-1)h(x) \le (d-1)h(x) + h(f(x)) + (2d-1)h(f) + O_d(1)$. Telescoping the first estimate at $f^j(x)$ after division by $d^{j+1}$ proves convergence and the second estimate. In particular $\widehat{h}_f(f(x)) = d\widehat{h}_f(x)$.

\newpage
\subsection{Primes where two iterates first coincide}

We now prove Proposition~\ref{prop:5.1}. By Northcott's theorem the minimum in $\mathcal{H}_K(f)$ is attained. A fixed linear fractional change alters ordinary heights by a bounded amount. Dividing by $d^j$ and taking the limit shows that simultaneous conjugation preserves canonical heights. Choose coordinates over $K$ so that
\[
H = \mathcal{H}_K(f) = 1 + h(f).
\]
Under the hypotheses of the proposition, $h(x_j) \ll H$ for $0 \le j \le n$ by~\eqref{eq:5.3}.

We seek an early index $i$ for which the primes where later points meet the other preimages of $x_{i+2}$ under $f^2$ have total weight $O(H)$. At a good prime where $x_j$ meets such a preimage but differs from $x_i$, the reductions of the two orbits must coincide within two steps. We count the primes at which this can happen.

Suppose $n$ is sufficiently large in terms of $d$. Take
\[
I = \{0,\dots,\lfloor n/4\rfloor\}, \qquad J = \{\lceil n/2\rceil,\dots,n-2\}.
\]
For $i \in I$, $j \in J$, let $S_{ij}$ consist of the good primes of $K$ for which
\[
x_i \not\equiv x_j \pmod{\mathfrak{p}}, \qquad x_{i+2} \equiv x_{j+2} \pmod{\mathfrak{p}}, \qquad \text{and put}\quad S_i = \bigcup_{j \in J} S_{ij}.
\]
Fix a difference $t = j-i$. At a good prime, once $x_s \equiv x_{s+t}$ holds, it persists up to $s = n-t$. If the first such index is $s_0$, the prime can belong to $S_{i,i+t}$ only for $i = s_0-1$ or $s_0-2$. In either case it belongs to $C_K(x_{n-t}, x_n)$, since $i+2 \le n-t$. The latter pair is distinct. Summing first for each $t$ gives, by~\eqref{eq:5.1},
\begin{equation}\label{eq:5.4}
\sum_{i \in I} \wt_K(S_i) \le 2 \sum_{t=1}^n \wt_K(C_K(x_{n-t}, x_n)) \ll nH.
\end{equation}

\subsection{Three points in a common fibre}

Discard indices $i$ for which $x_{i+2}$ is a branch value of $f^2 = f \circ f$. By Riemann--Hurwitz~\cite{stacks}, a degree-$d^2$ map of the line has total ramification $2d^2 - 2$. The $x_{i+2}$ are distinct, so at least $n/8$ indices remain for $n$ large. By~\eqref{eq:5.4}, some remaining $i$ has $\wt_K(S_i) \ll H$.

The fibre $(f^2)^{-1}(x_{i+2})$ has $d^2$ distinct points including $x_i$. Choose three others $a, b, c$, possible even for $d = 2$. The splitting field $L$ of the fibre over $K$ satisfies $[L:\mathbb{Q}] \le D(d^2)!$ by the faithful permutation action. Each chosen point has canonical height $\widehat{h}_f(x_{i+2})/d^2$ and hence height $O_d(H)$ by~\eqref{eq:5.3}. None equals an $x_j$ for $j \in J$, because $x_{j+2} \ne x_{i+2}$.

Let $T$ take $(a,b,c)$ to $(0,1,\infty)$. In homogeneous coordinates it is
\[
T(x) = \frac{(x \wedge a)(b \wedge c)}{(x \wedge c)(b \wedge a)}.
\]
Put $u_j = T(x_j)$ for $j \in J$. These elements of $L \setminus \{0,1\}$ are distinct. The coefficients of the two linear forms are trilinear in the three points, so $h(T) \le h(a) + h(b) + h(c) + O(1)$. Thus $h(u_j) \ll H$.

\newpage
\subsection{One set of primes for all the transformed points}

Let $S$ consist of the primes of $L$ above $\Bad(f) \cup S_i$ and the primes of pairwise collision among $x_i, a, b, c$. By~\eqref{eq:5.1}, \eqref{eq:5.2} and the choice of $i$, we have $\wt_L(S) \ll H$.

Outside $S$ the three chosen points have distinct reductions, so $T$ reduces to an invertible linear fractional map. Indeed, take locally primitive vectors for $a, b, c$. All three pairwise determinants are units, so the two linear forms defining $T$ have unit determinant.

Suppose $u_j$ reduces to $0,1$ or $\infty$ at $\mathfrak{q} \notin S$. Then $x_j$ reduces to one of $a, b, c$ and therefore has reduction different from $x_i$. Applying $f^2$ gives the same reduction for $x_{j+2}$ and $x_{i+2}$. These comparisons of $K$-points descend to the prime $\mathfrak{p}$ below $\mathfrak{q}$ because the residue field extension is injective. This puts $\mathfrak{p}$ in $S_{ij} \subset S_i$, a contradiction. Hence
\begin{equation}\label{eq:5.5}
\wt_L(W_L(\{u_j : j \in J\})) \le \wt_L(S) \ll H.
\end{equation}

\subsection{Interpolation in a block of consecutive iterates}

To apply Lemma~\ref{lem:4.1} we also need a lower height bound. Suppose a block of $2d+2$ consecutive indices in $J$ satisfies $h(u_j) < M = \delta H$ throughout, for $\delta > 0$ to be chosen. The map $g = T f T^{-1}$ sends each of the first $2d+1$ points in the block to its successor. We claim that
\begin{equation}\label{eq:5.6}
h(g) \le (2d+1)(d+1)M + O_d(1).
\end{equation}

Indeed, an input $[p:q]$ with output $[v:w]$ gives the linear equation
\[
w G_0(p,q) - v G_1(p,q) = 0
\]
in the $2d+2$ coefficients of two degree-$d$ binary forms. The row height is at most
\[
d h([p:q]) + h([v:w]) \le (d+1)M.
\]
The equations have a one-dimensional common kernel. For any solution, its cross product with the coprime forms of $g$ vanishes at $2d+1$ distinct inputs. This binary form has degree $2d$, so it vanishes identically. Coprimality then forces proportionality. Signed maximal minors give a coefficient vector for $g$, and the determinant bound at each place gives~\eqref{eq:5.6}.

Let $B$ send the first three $u_j$ in the block to $0,1,\infty$ in order. The formula for $T$ gives $h(B) \le 3M + O(1)$. Although $T$ was chosen over $L$, the composite $BT$ belongs to $\PGL_2(K)$ by uniqueness for the corresponding triple of $K$-points. Using the adjugate for $B^{-1}$, the coefficients of $B g B^{-1}$ have bidegree $(d+1, 1)$ in $B, g$. Minimality over $K$ gives
\[
H - 1 \le h(B g B^{-1}) \le h(g) + (d+1)h(B) + O_d(1) \le (2d+4)(d+1)\delta H + O_d(1).
\]
Choose $\delta = 1/(2(2d+4)(d+1))$. This is impossible for sufficiently large $H$.

For bounded $H$, Northcott's theorem and $h(x_j) \ll H$ bound $n$. Otherwise, split $J$ into disjoint consecutive blocks of length $2d+2$, discarding a final remainder. From each full block select a $u_j$ of height at least $\delta H$. Their heights are $O(H)$, and~\eqref{eq:5.5} bounds their common set of primes. Lemma~\ref{lem:4.1} with $r = D(d^2)!$ bounds the number of blocks in terms of $d, D$. This bounds $|J|$ and hence $n$, proving Proposition~\ref{prop:5.1}.\hfill$\square$

\newpage
\section{Canonical heights and uniform boundedness}

Looper~\cite[Thms.~1.2--1.3]{looper} deduces uniform boundedness and a lower bound in terms of critical height for polynomials over a fixed number field from the $abcd$ conjecture. For rational maps, Canci and Paladino~\cite{cp} use unit equations to bound preperiodic points in terms of the places of bad reduction. Proposition~\ref{prop:5.1} allows arbitrary rational maps with no bound on the number of such places.

\subsection{Silverman's dynamical Lang conjecture}

\begin{proof}[Proof of Theorem~B]
Let $N = N(d,D)$ be as in Proposition~\ref{prop:5.1}. If $P$ is wandering and $\widehat{h}_f(P) \le d^{-N}\mathcal{H}_K(f)$, the points $P, f(P),\dots, f^N(P)$ are distinct and
\[
\widehat{h}_f(f^j(P)) = d^j \widehat{h}_f(P) \le \mathcal{H}_K(f) \qquad (0 \le j \le N).
\]
This contradicts the proposition. Thus $c_{d,D} = d^{-N}$ suffices.
\end{proof}

We compare this bound with Silverman's formulation~\cite[Conj.~4.98]{silverman}, also given in~\cite[Conj.~3.17]{zhang}. Fix a projective embedding of the moduli space $\mathcal{M}_d$ of degree-$d$ maps up to conjugacy and write $h_{\mathcal{M}_d}$ for its height. Let $\mathfrak{R}_{f,K}$ be the minimal resultant ideal. Its exponent at $\mathfrak{p}$ is the least normalized resultant valuation among local conjugates of $f$.

Choose $f$ in minimizing $K$-coordinates. Each local minimum is at most $b_{\mathfrak{p}}$ in~\eqref{eq:5.2}. Consequently
\[
\log \mathrm{N}_{K/\mathbb{Q}}\mathfrak{R}_{f,K} \le D(2d\,h(f) + O_d(1)).
\]
The composite of the quotient map $\Rat_d \to \mathcal{M}_d$ with the embedding has $h_{\mathcal{M}_d}([f]) \le C(1 + h(f))$. Indeed, on a finite open cover of the parameter space this morphism is given by tuples of homogeneous polynomials of equal degree on each chart. The usual height bound for polynomial evaluation applies on every chart. The constant depends only on $d$ and the embedding. Thus every wandering $P \in \mathbb{P}^1(K)$ satisfies
\begin{equation}\label{eq:6.1}
\widehat{h}_f(P) \ge c' \max\{1, h_{\mathcal{M}_d}([f]), \log \mathrm{N}_{K/\mathbb{Q}}\mathfrak{R}_{f,K}\}
\end{equation}
with $c' > 0$ uniform for $[K:\mathbb{Q}] \le D$ once $d$ and the embedding are fixed.

\subsection{Morton--Silverman uniform boundedness on the line}

\begin{proof}[Proof of the corollary]
A preperiodic point $P$ has $\widehat{h}_f(P) = 0$ because its orbit is finite. Proposition~\ref{prop:5.1} forces $f^a(P) = f^b(P)$ for some $0 \le a < b \le N$. Since $d^a \ne d^b$, the cross product of the two iterates is a nonzero binary form of degree $d^a + d^b$. Counting its distinct geometric zeros gives
\[
\#\PrePer(f,K) \le \sum_{0 \le a < b \le N} (d^a + d^b).
\]
This is the bound conjectured by Morton and Silverman~\cite{ms} for $\mathbb{P}^1$.
\end{proof}

\subsection{AI disclosure}

Astra 6.3 (\texttt{gpt-6.3-astra}) in OpenAI Codex produced both arguments and wrote this manuscript. The deductions have not been independently verified.

\newpage
\phantomsection

\end{document}